\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage{enumitem}
\usepackage[colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
  pdftitle={Perfect secret sharing at the almost-entropic optimum},
  pdfauthor={Xuyang Peng}]{hyperref}
\setlist{itemsep=3pt,topsep=5pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\M}{\mathcal M}
\newcommand{\cone}{\overline{\Gamma^*}}
\newcommand{\slice}{\mathcal C}
\newcommand{\Hvec}{\mathbf H}
\newcommand{\one}{\mathbf 1}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\cT}{\mathcal T}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\Law}{Law}
\DeclareMathOperator{\Unif}{Unif}
\DeclareMathOperator{\id}{Id}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\eprint}[1]{\href{https://eprint.iacr.org/#1}{Cryptology ePrint Report #1}}
\title{Perfect secret sharing at the almost-entropic optimum}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Can vanishing relative leakage and reconstruction uncertainty reduce
the asymptotic cost of secret sharing? We prove that the answer is no
for every finite access structure. Every almost-entropic vector with
unit secret entropy satisfying the recovery and
privacy equations is a limit of normalized entropy vectors of perfect
schemes. The secret can be uniform, and log support sizes converge to
the same vector. The main step is to color a block of a finite source
and change its atom probabilities by exponentially small relative amounts.
The color becomes exactly uniform and independent of each of several
observations, with every observation law preserved. We prove this by
bounding the absolute row sums of a projection onto a sum of tensor powers.
One unconditional information inequality certifies the optimal rate.
Five participants are necessary and sufficient for a strict improvement
over linear schemes in maximum share size. We give a nine-participant
example of the duality separation that Kapre proved on 175 participants.
One structure has unattained supremal rate one and its dual has rate
at most $335/336$.
\end{abstract}

\section{Introduction}

In a perfect secret sharing scheme every authorized coalition can
reconstruct the secret, and every unauthorized coalition learns nothing
about it. Both conditions are linear equations in joint entropies. This
suggests a way to find the smallest possible shares. Take the closed
cone of entropy vectors, impose the equations, and minimize the largest
share entropy at unit secret entropy. The difficulty is the order of
these operations. A point of the cone can be approached by distributions
that violate every one of the equations.

Kaced~\cite[Question 2.8 and Conclusion]{Kaced} asked whether allowing
vanishing relative leakage and missing information could improve the
optimal rate. Csirmaz~\cite[\S\S2.3 and 5]{Csirmaz} asked whether the
cone optimization can give a strictly smaller complexity than perfect
schemes, even in the special case where the cone gives complexity one.
We prove equality for every access structure. In fact one can impose
the equations before taking limits and recover the entire normalized
region, including the entropies of coalitions.

\subsection{The realization theorem}

Let $P$ be a finite set of $n$ participants. An access structure
$\A\subseteq 2^P$ is upward closed, contains $P$ and excludes
$\varnothing$. Write $s$ for a further index and use juxtaposition for
union, so $sP=\{s\}\cup P$. All random variables have finite alphabets.
Logarithms are to base two unless written $\ln$. A scheme consists
of a secret $S$ of positive entropy and shares $(Z_i)_{i\in P}$. Write
$Z_A=(Z_i)_{i\in A}$. Perfection means
\[
 H(S\mid Z_A)=0\quad(A\in\A),\qquad
 I(S;Z_B)=0\quad(B\notin\A).
\]
Equivalently, a dealer given any secret value in its support samples
from the corresponding conditional law. The authorized decoders make
no errors, and the distribution seen by each unauthorized coalition is
the same for every secret value.

For a tuple $V$ indexed by $E$, write $\Hvec(V)(A)=H(V_A)$ for
$A\subseteq E$. The closure of these vectors is the almost-entropic
cone $\cone_E$. For a set function $h$ use the notation
$h(A\mid B)=h(AB)-h(B)$ and
$I_h(A;B\mid C)=h(AC)+h(BC)-h(ABC)-h(C)$, omitting $C$ when empty.
Set
\[
 \slice(\A)=
 \left\{h\in\cone_{sP}:
  h(s)=1,\quad h(s\mid A)=
  \begin{cases}
    0&A\in\A,\\
    1&A\notin\A
  \end{cases}
  \quad(A\subseteq P)\right\}.
\]
For a variable $W$ put $H_0(W)=\log|\supp W|$ and
$H_\infty(W)=-\log\max_w\Pr[W=w]$.

\begin{theorem}[Perfect realization]\label{thm:main}
Fix $h\in\slice(\A)$ and $\varepsilon>0$. For every sufficiently
large integer $\ell$ there is a perfect scheme $V=(S,(Z_i)_{i\in P})$
with rational probabilities and a uniform $\ell$-bit secret such that
for every $C\subseteq sP$,
\begin{equation}\label{eq:main}
 h(C)-\varepsilon\ \le\ \frac{H_\infty(V_C)}{\ell}
 \ \le\ \frac{H_0(V_C)}{\ell}\ \le\ h(C)+\varepsilon .
\end{equation}
Consequently $\slice(\A)$ is exactly the closure of the vectors
$\Hvec(V)/H(S)$ of perfect schemes.
\end{theorem}

The bounds enclose every R\'enyi entropy of order in $[0,\infty]$,
including Shannon entropy. In particular, one choice of a scheme
works for all orders and all coalitions.

Define the complexity and its almost-entropic relaxation by
\[
 \sigma(\A)=\inf_{V\ \mathrm{perfect}}\max_{i\in P}\frac{H(Z_i)}{H(S)},
 \qquad
 \bar\sigma(\A)=\min_{h\in\slice(\A)}\max_{i\in P}h(i).
\]
A perfect scheme exists by splitting the same uniform secret additively
and independently given the secret over each minimal authorized set.
Every unauthorized coalition sees only proper parts of the splits.
The minimum exists since subadditivity bounds every coordinate on a
closed sublevel set. Both quantities are at least one. Indeed, for
$i$ in a minimal authorized set $A$, putting $B=A\setminus\{i\}$ gives
\begin{equation}\label{eq:pivot}
 h(i)\ge h(i\mid B)\ge I_h(s;i\mid B)=1 .
\end{equation}

\begin{corollary}\label{cor:rate}
For every $\A$,
\[
 \sigma(\A)=\bar\sigma(\A)
   =\inf_{\substack{V\ \mathrm{perfect}\\ S\ \mathrm{uniform}}}
      \max_{i\in P}\frac{\log|\supp Z_i|}{\log|\supp S|}.
\]
This value is also the infimum of $\liminf\max_i H(Z_i)/H(S)$ over
sequences with $H(S)\to\infty$ along which $H(S\mid Z_A)$ for
$A\in\A$ and $I(S;Z_B)$ for $B\notin\A$ are all $o(H(S))$.
\end{corollary}
\begin{proof}
Normalization gives the lower bound $\bar\sigma$ for perfect schemes.
For a sequence with vanishing relative defects and finite lower limit
of the costs, pass to a subsequence realizing that limit. Subadditivity
bounds the normalized vectors, so a further subsequence converges to
a point of $\slice(\A)$. Theorem~\ref{thm:main} applied to a minimizer
gives the matching upper bounds.
\end{proof}

We call $R(\A)=1/\sigma(\A)$ the supremal rate. In alphabet terms
the rate of a scheme with secret alphabet $\Sigma$ and common share
alphabet $\Lambda$ is $\log|\Sigma|/\log|\Lambda|$. One can take the
secret uniform and embed every share support into an alphabet of the
largest size. Thus the corollary applies with this convention as well.

The complexity is unchanged if one allows discrete variables with
finite entropies as in~\cite{Csirmaz,Kapre}. Merge all but the first
$k$ symbols in each coordinate. Each subtuple entropy increases to
its original value, since each fixed atom is eventually isolated.
Thus the original vector belongs to the closed cone, and perfection
puts its normalization in $\slice(\A)$.

\subsection{Consequences and prior work}

\paragraph{Partial sharing.}
Jafari and Khazaei~\cite{JK} measure the advantage of authorized
coalitions by the gap
\[
 d(h)=\min_{B\notin\A} h(s\mid B)-\max_{A\in\A} h(s\mid A).
\]
For entropy vectors this is the least information an authorized
coalition has about the secret minus the most information an
unauthorized coalition has. Their wiretap coding theorem converts a
positive gap into statistical security. They also obtain perfect
security for linear schemes. In Section~\ref{sec:partial} we obtain
perfect security for arbitrary schemes at the same asymptotic cost.
The resulting formula for $R(\A)$ has a dual form. A single
unconditional linear information inequality with real coefficients
certifies the optimum even when no scheme attains it.

\paragraph{Linear versus general schemes.}
An advantage of general perfect schemes over linear ones was known
on twelve participants from the Fano and non-Fano ports
\cite{BL,Khazaei}. The minimum number was between five and twelve.
Khazaei~\cite{Khazaei} found fifteen five-participant structures with
a statistical advantage over linear schemes in the region of share
sizes. For one of them, $\Gamma_{30}$, the advantage holds even for
the largest share. We transfer these constructions to perfect security,
giving
\[
 14/9\le \sigma(\Gamma_{30}) < 1.6502 < 5/3
   =\sigma_{\rm lin}(\Gamma_{30}).
\]
Together with the characterization for four or fewer participants,
this settles the perfect threshold at five.

\paragraph{Duality.}
The dual access structure is
$\A^\perp=\{A\subseteq P:P\setminus A\notin\A\}$.
Csirmaz~\cite{Csirmaz} proved a separation for $\bar\sigma$ on
174 participants. Beimel, Farràs and Moya~\cite[\S6.4]{BFM} obtained
a statistical separation. Kapre~\cite[Theorem 1]{Kapre} disproved
the perfect complexity conjecture of Csirmaz on 175 participants,
with primal complexity one and dual complexity at least $1926/1925$.
His finite schemes use uniform secrets and have log-alphabet ratios
tending to one, so they also disprove the alphabet-rate conjecture
of Bogdanov~\cite[Conjecture 1]{Bogdanov}. Section~\ref{sec:dual}
gives a nine-participant pair with a larger certified gap,
\[
 R(\A)=1,\qquad R(\A^\perp)\le 335/336 .
\]
We use the matroid of Larson and Le~\cite{LL} and the obstruction
found by Boege~\cite{Boege} for its dual. An integer certificate gives
the stated gap for all feasible entropy vectors. Rate one on the first
side is a supremum only. This leaves open whether the dual of an
\emph{ideal} structure, one attaining rate one, is ideal.

\subsection{The obstacle to exact privacy}

Small recovery defects have a direct remedy. After a type-class
approximation an authorized coalition sees a short list of possible
secrets. The dealer can split the list index among its members.
Kaced~\cite{Kaced} already showed how to repair reconstruction at
small cost. Leakage behaves differently. If a coalition has learned
something about the secret, appending information to its shares
preserves at least that much leakage.

Kapre~\cite[Lemma 2 and Theorem 3]{Kapre} solves the privacy problem
for the spanning sets of any loopless almost-entropic matroid. He
prunes a type class so that each basis identifies the whole share
tuple, then applies Tverberg's theorem to the vectors of indicators
of unauthorized views. A common point of the convex hulls supplies
identical view laws for different secret values. The dimension count
uses the rank drop from every basis to every nonspanning set. In
general, an authorized set need only recover the secret. It may have
much less entropy than an unauthorized set.

We change both the secret and the distribution of the shares.
Let $X$ denote the old secret and $U_1,\ldots,U_r$ the views of the
unauthorized coalitions. We color strings $X^m$ to obtain a new
secret. For one observation $U_i^m$ one could balance the colors by
adjusting probabilities separately inside each observation fiber.
A second observation generally cuts across the first partition, so
the adjustments interfere. Instead we impose all marginal equations
at once, by projecting onto the sum of the spaces of functions of the
individual observations.

Two estimates make this possible. First, the projection has
subexponential absolute row sums, and the mass of each row over any
fixed $X^m$-fiber has an additional exponential saving. Second, in
repeated corrections using the \emph{same} random coloring, centering
forces strings to recur in the moment expansion. Each recurrence
earns the fiber saving. Section~\ref{sec:color} uses the row estimates
to solve the exact equations with positive weights.
Section~\ref{sec:row} proves the estimates.
Section~\ref{sec:build} then constructs the perfect schemes.

\section{Exact privacy by reweighting a random coloring}\label{sec:color}

Let $\mu$ be a strictly positive probability measure on a finite set
$\Omega$. Fix a variable $X:\Omega\to\mathcal X$ and observations
$U_i$ on $\Omega$, indexed by a finite nonempty set $I$. The key
parameter is
\[
 \alpha=\max_{i,u,x:\,\Pr_\mu[U_i=u]>0}
                  \Pr_\mu[X=x\mid U_i=u].
\]
Superscripts $m$ on variables denote the coordinatewise maps on
$\Omega^m$. Write $[K]=\{1,\ldots,K\}$.

\begin{theorem}[Exact coloring]\label{thm:color}
Fix $0<R<-\log\alpha$. For every sufficiently large $m$ there are a
map $g:\mathcal X^m\to[K]$, $K=2^{\floor{mR}}$, and a probability law
$\nu$ on $\Omega^m$ such that
\begin{align}
 \Law_\nu(g(X^m),U_i^m)
   &=\Unif[K]\otimes\Law_{\mu^m}(U_i^m)\quad(i\in I),\label{eq:color}\\
 \left\|\frac{d\nu}{d\mu^m}-1\right\|_\infty
   &\le 2^{-cm}\label{eq:close}
\end{align}
for some $c>0$ independent of $m$. If $\mu$ is rational, $\nu$ can be
chosen rational.
\end{theorem}

The observation marginals in~\eqref{eq:color} are prescribed separately.
The joint law of all observations can change. The rate threshold has
a simple explanation. On an observation fiber giving conditional mass
$\alpha^m$ to one string, that string's color must have conditional
mass at least $(1-2^{-cm})\alpha^m$ under the new law. Exact uniformity
requires this to be at most $1/K$.

Work in the real Hilbert space $H=L^2(\mu)$ and write $Q_i$ for
conditional expectation given $U_i$. In $H^{\otimes m}=L^2(\mu^m)$
let $P_m$ be the orthogonal projection onto
\[
 \sum_{i\in I}\ran Q_i^{\otimes m}.
\]
The $i$th summand is exactly the space of functions of $U_i^m$.
Matrices act on function values, so
$P_m f(z)=\sum_y P_m(z,y)f(y)$ with the probability weights included
in the entries. The following lemma is proved in Section~\ref{sec:row}.

\begin{lemma}[Row bounds]\label{lem:row}
There are numbers $b_m=\exp(o(m))$ such that, for every $z\in\Omega^m$
and $x\in\mathcal X^m$,
\begin{equation}\label{eq:row}
 \sum_y|P_m(z,y)|\le b_m,\qquad
 \sum_{y:X^m(y)=x}|P_m(z,y)|\le b_m\alpha^m .
\end{equation}
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{thm:color} assuming Lemma~\ref{lem:row}]
Fix $m$ and abbreviate $P_m$ to $P$. A nonnegative density $f$
has the prescribed observation marginals precisely when
$Pf=\one$. Indeed, $f-\one$ must be orthogonal to all functions of
each observation. Constants lie in $\ran P$, so this condition includes
normalization.

\paragraph{The correction equation.}
Choose the color of each distinct string $x\in\mathcal X^m$
independently and uniformly in $[K]$. For a fixed color $a$ let $M$
multiply by $K\one_{\{g(X^m)=a\}}$. We seek the conditional law
given color $a$ in the form $Mw\,d\mu^m$ with $w$ close to $\one$.
On $\ran P$ the equation $PMw=\one$ becomes
\begin{equation}\label{eq:correction}
  (\id-T)w=\one,\qquad T=P(\id-M).
\end{equation}
We will control the first few iterates $T^k\one$ and show that one
fixed power of $T$ is a contraction in the supremum norm. The large
multiplier $K$ makes a direct absolute row bound on $T$ too costly.

\paragraph{Repeated strings in the moment expansion.}
Write $D_x=1-K\one_{\{g(x)=a\}}$. These random variables are
independent across distinct strings, have mean zero, and satisfy
$\E |D_x|^j\le 2K^{j-1}$ for $j\ge2$. For fixed positive integers
$k,q$, deterministic $f$ with $\|f\|_\infty\le1$, and any $z$,
we claim that
\begin{equation}\label{eq:moment}
 \E |(T^k f)(z)|^{2q}
       \le C_{k,q}\, b_m^{2qk}(K\alpha^m)^{qk}.
\end{equation}
A single path in $T^k f(z)$ contributes
\[
 \left(\prod_{t=1}^k P(y_{t-1},y_t)D_{X^m(y_t)}\right) f(y_k),
 \qquad y_0=z .
\]
Expand the even moment into $2q$ such paths. Partition the $2qk$
steps according to equality of the strings $X^m(y_t)$ at their
destinations. A singleton block makes the expectation vanish. With
$d$ blocks left, $d\le qk$, and the absolute expectation of the
random factors is at most $2^dK^{2qk-d}$.

For a fixed partition, sum absolute matrix weights in path order,
restarting at $z$ for each new path. On the first visit to a block,
the sum over the next destination is at most $b_m$. On each subsequent
visit the string has been fixed by the past, so the sum is at most
$b_m\alpha^m$ by~\eqref{eq:row}. These bounds are uniform in the
history. Bounding sums over completions backwards therefore gives
$b_m^{2qk}\alpha^{m(2qk-d)}$ for the total path weight. Since
$K\alpha^m<1$ and $2qk-d\ge qk$, summing over partitions gives
\eqref{eq:moment}.

\paragraph{One coloring for all equations.}
Set $\Delta=-\log\alpha-R>0$, $\eta=2^{-m\Delta/4}$ and
$N=|\Omega|^m$. Choose fixed integers $L,q$ such that
\[
 L\Delta/4>\log|\Omega|,\qquad
 q\Delta/2>R+2\log|\Omega|.
\]
For $1\le k\le L$, Markov's inequality and~\eqref{eq:moment} give
\[
 \Pr\big[|(T^kf)(z)|>\eta^k\big]\le 2^{-mqk\Delta/2+o(m)} .
\]
Take a union bound over these $k$, all colors, all $z$, and $f$ equal
to $\one$ or any one of the $N$ point indicators. The number of tests
is at most $LKN(N+1)$. Thus one coloring satisfies, for every color,
\[
 \|T^k\one\|_\infty\le\eta^k\quad(1\le k\le L),\qquad
 \|T^L\|_{\infty\to\infty}\le N\eta^L .
\]
The second bound sums the absolute matrix entries in each row.

For this coloring $N\eta^L$ tends to zero exponentially. Summing
the series $w_a=\sum_{k\ge0}T^k\one$ in blocks of length $L$ gives
\[
 \|w_a-\one\|_\infty \le
 \frac{\sum_{k=1}^{L-1}\eta^k+N\eta^L}{1-N\eta^L}.
\]
In particular $w_a$ is strictly positive for large $m$. It belongs to
$\ran P$ and solves~\eqref{eq:correction}. The measure with density
$Mw_a$ is a probability measure supported on color $a$ and has all
the prescribed marginals. Mix these measures uniformly over $a$.
At each $y$ the resulting density is exactly $w_{g(X^m(y))}(y)$.
This proves both conclusions with a suitable $c>0$.

For rational $\mu$, choose a basis of $\ran P$ among the indicators of
observation fibers. Its weighted Gram matrix and inverse are rational,
so the projection matrix is rational. The contraction of $T^L$
makes $\id-T$ invertible, hence $w_a=(\id-T)^{-1}\one$ is rational
as well.
\end{proof}

\section{Row bounds for sums of tensor powers}\label{sec:row}

We prove Lemma~\ref{lem:row}. Put $V_i=\ran Q_i$. If the $Q_i$
commuted, inclusion-exclusion would express $P_m$ as a signed sum
of a bounded number of products of the $Q_i^{\otimes m}$. Each such
product is stochastic and puts mass at most $\alpha^m$ on each
$X^m$-fiber. In general the inclusion-exclusion formula fails.
We use alternating differences of the actual projections to recover
a cancellation on each summand. This gives an expansion in products
with a controlled cost for exceptional tensor positions.

In the Hilbert norm, one can decompose a vector in $\sum_i V_i^{\otimes m}$
into summands with bounds uniform in $m$. This also follows from
Hartz's closed-sum theorem for full Fock spaces~\cite[Corollary 5.8]{Hartz}
by complexifying, taking a bounded right inverse to summation and
projecting to degree $m$. Passing directly from Hilbert norm to absolute
row sums could lose an exponential factor. We prove the decomposition
and the more precise expansion together.

\subsection{Products and their cost}

For $\varnothing\ne J\subseteq I$ let
$W_J=\bigcap_{i\in J} V_i$, and let $Q^J$ denote the projection onto
$W_J$. Let $\cT_J$ be the operator-norm closure of the set of products
of $Q_i$, $i\in J$, in which every element of $J$ occurs at least once.
Write $\|\cdot\|$ for the Hilbert norm or its induced operator norm.
Every $T\in\cT_J$ fixes $W_J$ pointwise, preserves $W_J^\perp$, and
has norm at most one.

\begin{lemma}\label{lem:words}
There exists $0<\rho<1$ such that for every nonempty $J\subseteq I$
and every $T\in\cT_J$,
\begin{equation}\label{eq:rho}
 \|T|_{W_J^\perp}\|\le \rho .
\end{equation}
Moreover $Q^J\in\cT_J$, and every $T\in\cT_J$ is stochastic with
row mass at most $\alpha$ on any $X$-fiber.
\end{lemma}
\begin{proof}
Prove the contraction first for products by induction on $|J|$.
For a singleton the restriction is zero. Otherwise consider the
shortest initial segment in order of action that uses every index.
If its last projection is $Q_i$, the preceding product uses exactly
$J\setminus\{i\}$. If the claimed bound failed, there would be unit
vectors in $W_J^\perp$ whose norm loss under such products tends to
zero. By finite dimensionality pass to a subsequence on which the
vectors converge to $v$ and $i$ is fixed. The loss before $Q_i$ also
tends to zero. By the inductive bound the distances of the inputs
to $W_{J\setminus\{i\}}$ tend to zero. That subspace is fixed, so the
vectors immediately before $Q_i$ converge to the same $v$. Thus
$\|Q_iv\|=1$ and $v\in V_i$, putting the unit vector $v$ in both $W_J$
and $W_J^\perp$. This proves the bound. Take a common $\rho$ over
the finitely many $J$ and pass to the closure.

Powers of any one such product converge to $Q^J$. Each row of a
product is a mixture of rows of its rightmost matrix $Q_i$.
These are the conditional laws given $U_i$, proving the remaining
claims also for limits.
\end{proof}

Fix $\mu_*=\min_\omega\mu(\omega)$ and
$B\ge\max\{\rho^{-1},\mu_*^{-1/2}/\alpha\}$. We allow terms
\begin{equation}\label{eq:term}
 A_E\otimes T^{\otimes E^c},\qquad E\subseteq[m],\qquad T\in\cT_J ,
 \qquad\text{of cost } B^{|E|}\|A_E\|.
\end{equation}
Here $E^c=[m]\setminus E$, and the factors act in the indicated
positions. The arbitrary operator $A_E$ acts jointly on the exceptional
positions and includes the scalar coefficient, with its sign. An
empty tensor power is $\R$. The cost of an expansion is the sum of
the costs of its terms.

Products of terms for $J_1,J_2$ have the same form for $J_1\cup J_2$,
with exceptional set the union of the two exceptional sets. Indeed
the ordinary factors are contractions on the extra positions, and
outside the union the product belongs to $\cT_{J_1\cup J_2}$ by
continuity of multiplication. Thus the cost of multiplying expansions
is at most the product of their costs.

For $e=|E|$, an absolute row sum of $A_E$ is at most
$\mu_*^{-e/2}\|A_E\|$. To see this, apply $A_E$ to the signs of the
row, a function of $L^2$ norm at most one, and bound point evaluation
by $\mu_*^{-e/2}$. The ordinary factor has row sum one and mass at
most $\alpha^{m-e}$ on the specified coordinates of any $X^m$-fiber.
Consequently the cost bounds the full absolute row sum, and the cost
times $\alpha^m$ bounds the absolute row sum on the fiber.

\subsection{Alternating differences}

Let $P_{J,m}$ be the orthogonal projection onto
$V_{J,m}=\sum_{i\in J}V_i^{\otimes m}$, with $P_{\varnothing,m}=0$.
Define
\begin{equation}\label{eq:mobius}
 D_{J,m}=\sum_{S\subseteq J}(-1)^{|J|-|S|}P_{S,m},
 \qquad P_{J,m}=\sum_{S\subseteq J}D_{S,m}.
\end{equation}
For $|J|\ge2$ and $i\in J$ we have
\begin{equation}\label{eq:cancel}
 D_{J,m}Q_i^{\otimes m}=-D_{J\setminus\{i\},m}Q_i^{\otimes m}.
\end{equation}
Indeed, every $P_{S,m}$ with $i\in S$ acts as the identity on
$V_i^{\otimes m}$, and their signs sum to zero. The other terms give
the right side.

\begin{proposition}\label{prop:induction}
For each nonempty $J$ of size $r$ the following hold for all $m\ge1$.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item There are linear maps $L_i:V_{J,m}\to V_i^{\otimes m}$,
 $i\in J$, such that $\sum_i L_i v=v$ and $\sum_i\|L_i\|$ is bounded
 independently of $m$.
 \item $D_{J,m}$ admits a finite expansion into terms
 \eqref{eq:term} for $J$ of total cost at most
 \[
    \exp\big(C_J(1+\log m)^{r-1}\big).
 \]
 Each term separately has range contained in $V_i^{\otimes m}$
 for some $i\in J$ that can depend on the term.
\end{enumerate}
\end{proposition}

\begin{proof}
We induct on $r$. For $J=\{i\}$ take the identity decomposition and
$D_{J,m}=Q_i^{\otimes m}$. Fix $r\ge2$ and assume both conclusions for
all proper nonempty subsets of $J$. We first estimate $D_{J,m}$ away
from the common subspace. The range requirement in (ii) for smaller
sets permits this estimate before we have the decomposition in (i)
for $J$.

\paragraph{Decomposition by tensor positions.}
Write $W=W_J$ and $G=W^\perp$. Split each tensor position as $W\oplus G$.
The resulting orthogonal subspaces are indexed by the set $E$ of
positions in $G$. The projections $Q_i$ for $i\in J$ commute with
$Q^J$. It follows that every subspace in this decomposition reduces
each $Q_i^{\otimes m}$ and hence every $P_{S,m}$ for $S\subseteq J$.
For $d=|E|$, on the subspace indexed by $E$ the range of $P_{S,m}$ is
the tensor product of $W^{\otimes E^c}$ and
\[
 U_{S,d}=\sum_{i\in S}(V_i\cap G)^{\otimes d}.
\]
Let $D_d^\circ$ be the alternating difference of the projections onto
$U_{S,d}$ in $G^{\otimes d}$, with signs as in~\eqref{eq:mobius}.
Then $D_{J,m}$ acts there by $D_d^\circ$ on the $G$ positions and
the identity on the $W$ positions. For $d=0$, $U_{S,0}=\R$ for
nonempty $S$, and $U_{\varnothing,0}=0$.

\paragraph{Decay on $G^{\otimes d}$.}
On $U_{J,d}$ use the norm
\[
 \|v\|_*=\min\left\{\sum_{i\in J}\|v_i\|:
           v=\sum_{i\in J}v_i,\quad v_i\in(V_i\cap G)^{\otimes d}\right\}.
\]
We claim that, for $d\ge1$ and some fixed $C$,
\begin{equation}\label{eq:decay}
 \|D_d^\circ v\|_*\le a_d\|v\|_*,
 \qquad a_d=\rho^d\exp\big(C(1+\log d)^{r-2}\big).
\end{equation}
For a single $v_i$ apply~\eqref{eq:cancel} with $m=d$ and expand
$D_{J\setminus\{i\},d}$ by induction. After right multiplication by
$Q_i^{\otimes d}$, a term with exceptional set $F$ has ordinary factor
in $\cT_J$. Thus on $G^{\otimes d}$ its norm is at most
\[
 \|A_F\|\rho^{d-|F|}\ \le\ \rho^d B^{|F|}\|A_F\|.
\]
Project the output of each term back to $G^{\otimes d}$. By (ii)
at the smaller set, before projection the output belongs to a single
$V_j^{\otimes d}$, and afterwards it belongs to
$(V_j\cap G)^{\otimes d}$ by commutation. The sum of the outputs
already lies in $G^{\otimes d}$. We therefore have an admissible
decomposition of $D_d^\circ v_i$ whose sum of norms is bounded by
$\rho^d$ times the inductive cost times $\|v_i\|$. Sum over an
optimal decomposition of $v$ to get~\eqref{eq:decay}.

The operator $D_d^\circ$ is self-adjoint with range in $U_{J,d}$.
Every eigenvector with nonzero eigenvalue lies in $U_{J,d}$, so
applying~\eqref{eq:decay} to eigenvectors gives
\begin{equation}\label{eq:spectral}
                     \|D_d^\circ\|\le a_d .
\end{equation}
This passage to the Hilbert norm incurs no dimension-dependent loss.

\paragraph{Uniform decomposition.}
Let $F_{J,m}=P_{J,m}-D_{J,m}$, a signed sum of projections for proper
subsets. For $v\in U_{J,d}$ the inductive decompositions of these
projected vectors, followed by projection of the components back to
$G^{\otimes d}$, give $\|F_{J,d}v\|_*\le C'\|v\|$ uniformly in $d\ge1$.
Since $v=F_{J,d}v+D_d^\circ v$, we have
\[
 (1-a_d)\|v\|_*\le C'\|v\|.
\]
For all large $d$ we have $a_d\le1/2$. The remaining finitely many
$d$, including zero, admit a common bound by finite dimensionality.

For linearity, take the right inverse of summation from the Hilbert
direct sum of the component spaces onto $U_{J,d}$ obtained by
restricting summation to the orthogonal complement of its kernel.
This minimizes the sum of squared component norms, so the norm of the
output tuple is at most $\|v\|_*$. We have just bounded this right
inverse uniformly in $d$. Tensor it with the identity on the $W$
positions and take the orthogonal direct sum over $E$. Grouping the
outputs by $i$ proves (i), since there are only $r$ components.

\paragraph{Expansion.}
Abbreviate $D_{J,m},P_{J,m},F_{J,m}$ to $D,P,F$.
Since $DP=PD=D$, for every integer $L\ge2$ we have the exact identity
\begin{equation}\label{eq:telescoping}
                D=\sum_{j=1}^{L-1}D^j F+D^L .
\end{equation}
By~\eqref{eq:mobius}, $F$ is the sum of the $D_{S,m}$ over proper
subsets of $J$. Their total inductive cost is at most
$M_m=\exp(C''(1+\log m)^{r-2})$. If a term $A$ has range in
$V_i^{\otimes m}$, then by~\eqref{eq:cancel}
\[
       DA=-D_{J\setminus\{i\},m} Q_i^{\otimes m} A .
\]
This expands at a cost at most $M_m$ times that of $A$. The new
terms have ordinary factors in $\cT_J$, and each has range in
one summand by the leftmost factor. Iterating, we obtain the desired
form for $D^j F$ at cost at most $M_m^{j+1}$.

It remains to represent $D^L$ exactly. For each $E$ of size $d$,
use $(D_d^\circ)^L$ on the $G$ positions, extended by zero off
$G^{\otimes d}$, and $Q^J$ on all remaining positions. Split the
output on the $d$ positions by the uniform right inverse just proved.
As $W\subseteq V_i$ for all $i\in J$, every resulting term has range
in a single $V_i^{\otimes m}$. Lemma~\ref{lem:words} gives
$Q^J\in\cT_J$, so the cost for this $E$ is at most
\[
 C_0 B^d \|D_d^\circ\|^L .
\]
By~\eqref{eq:spectral}, $\|D_d^\circ\|\le\rho^{d/2}$ for
$d\ge d_0$ with $d_0$ fixed. It is always at most $2^r$. Choose
$L=O(1+\log m)$ large enough that $mB\rho^{L/2}\le1/2$. For
$d\ge d_0$ the total cost is bounded by
$C_0\sum_{d\ge d_0}(mB\rho^{L/2})^d$. For $d<d_0$ it is bounded by
\[
 C_0\,2^{rL}\sum_{d<d_0}\binom md B^d ,
\]
a polynomial bound in $m$. Together with the bound $L M_m^L$ for the
other terms of~\eqref{eq:telescoping}, this proves (ii).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:row}]
Sum the expansions of Proposition~\ref{prop:induction} over
nonempty $J\subseteq I$ using~\eqref{eq:mobius}. For fixed one-letter
data the total cost is $\exp(o(m))$. The two row estimates for
\eqref{eq:term} give~\eqref{eq:row}.
\end{proof}

\section{Realizing all coalition entropies}\label{sec:build}

We recall two facts about the almost-entropic cone. First,
independent products add entropy vectors. To approximate a positive
multiple $\lambda h$ of an entropy vector, keep $k$ independent copies
with probability $\lambda/k$ and otherwise replace every coordinate
by an erasure symbol. Make the choice visible in each coordinate.
Every nonempty subtuple has entropy $\lambda h(C)$ plus the binary
entropy of the choice, which tends to zero. Taking limits gives a
closed convex cone. All its elements are polymatroids, that is,
monotone submodular set functions vanishing at the empty set.

Second, call a tuple \emph{quasi-uniform} if every subtuple is uniform
on its support. We use the type-class construction underlying the
approximation of Chan and Yeung~\cite{CY}.

\begin{lemma}\label{lem:types}
Every $h\in\cone_E$ is a limit of $\Hvec(V)/b$ for quasi-uniform
tuples $V$ and positive integers $b\to\infty$. For such a tuple,
given any possible value of a subtuple $V_B$, the compatible values
of $V_A$ form a uniform list of size $2^{H(V_A\mid V_B)}$.
\end{lemma}
\begin{proof}
Approximate $h$ first by an entropy vector of a finite law and then,
by continuity on that alphabet, by one of a rational law. Choose $b$
a large multiple of the common denominator and use the uniform law
on strings of length $b$ with exactly those empirical frequencies.
Coordinate permutations of the $b$ positions preserve this law and
act transitively on each marginal type class. The marginal is thus
uniform on that class. The multinomial formula and Stirling's formula
give convergence of its log size divided by $b$ to the corresponding
entropy. Choose $b$ sufficiently large for each successive law.
Finally, on every compatible pair the conditional probability is
$|\supp V_B|/|\supp V_{AB}|$, which proves the list assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $\M$ be the family of minimal authorized sets and $\B$ the family
of maximal unauthorized sets. Apply Lemma~\ref{lem:types} to $h$ and
write $(X,(Y_i)_{i\in P})$ for an approximating tuple of law $\mu$
and scale $b$. Define
\[
 p=\min_{B\in\B}H_\mu(X\mid Y_B),\qquad
 u=\sum_{A\in\M}|A|H_\mu(X\mid Y_A).
\]
Along the approximations, $p/b\to1$, $H_\mu(X)/b\to1$, and $u/b\to0$.
Choose $0<R<p$ with $R/b\to1$. We now fix one approximation and
its $R$. All estimates as $m\to\infty$ in this proof refer to these
fixed data.

\paragraph{The secret.}
Take $\Omega$ to be the support of the tuple and use the observations
$Y_B$, $B\in\B$. The list assertion gives $\alpha=2^{-p}$.
Given the desired length $\ell$, take $m=\lceil\ell/R\rceil$ and
apply Theorem~\ref{thm:color}. Under the new law $\nu$, take $S$
to be the first $\ell$ bits of the $\floor{mR}$-bit color of $X^m$.
It is uniform and independent of every unauthorized $Y_B^m$, by
containment in a maximal unauthorized set. The new law is rational
and has the full old support.

\paragraph{The shares.}
For each $A\in\M$, enumerate the possible $X^m$-strings given each
value of $Y_A^m$. All these lists have size
$L_A=2^{mH_\mu(X\mid Y_A)}$. Let $J_A$ be the index of the actual
string, viewed as an element of $\mathbb Z/L_A\mathbb Z$.
Given the entire block, sample uniformly a tuple
$(J_{A,i})_{i\in A}$ with sum $J_A$, independently for different $A$.
Give participant $i$ the share
\[
 Z_i=\big(Y_i^m,(J_{A,i}: A\in\M,\ i\in A)\big).
\]
The dealer can sample the block conditionally on $S$ and then make
these splits, using rational probabilities throughout. An authorized
coalition contains some $A\in\M$ and recovers both the list and the
index, hence $X^m$ and $S$. An unauthorized coalition sees a proper
part of every split. Each such part has the uniform product law
given the entire block, since the number of completions is independent
of the index. Their joint conditional law is constant. This preserves
exact independence from $S$.

\paragraph{All subtuples.}
For $C\subseteq sP$ denote the old subtuple by $V_C^0$ and the new
one by $V_C$. Put $\xi=2^{-cm}$ from~\eqref{eq:close}. Under $\nu$,
every positive atom of $(V_C^0)^m$ has probability between
$(1-\xi)2^{-mH_\mu(V_C^0)}$ and $(1+\xi)2^{-mH_\mu(V_C^0)}$.
In particular, since every value of $S$ has probability $2^{-\ell}$,
the number of $X^m$-strings mapped to any one value is at most
\[
                 \frac{2^{mH_\mu(X)-\ell}}{1-\xi}.
\]
This bounds the number of old atoms merged when replacing $X^m$ by
$S$ in any subtuple containing the secret. The same bound is at
least one and hence works also for subtuples without the secret.
Appending split components can only decrease the largest atom and
adds at most $mu$ to log support. We obtain
\begin{align*}
 H_\infty(V_C)&\ge mH_\mu(V_C^0)-(mH_\mu(X)-\ell)
                         -\log\frac{1+\xi}{1-\xi},\\
 H_0(V_C)&\le mH_\mu(V_C^0)+mu.
\end{align*}
For fixed data $m/\ell\to 1/R$. The two bounds divided by $\ell$
therefore tend to
\[
 \frac{H_\mu(V_C^0)}R-\left(\frac{H_\mu(X)}R-1\right)
 \quad\text{and}\quad
 \frac{H_\mu(V_C^0)}R+\frac uR ,
\]
respectively. Both approach $h(C)$ as the base approximation improves.
Choose the base data first to bring all these limits within
$\varepsilon/2$, then take $\ell$ sufficiently large. This gives
\eqref{eq:main}. For the reverse inclusion every perfect scheme
normalized by $H(S)$ belongs to the closed set $\slice(\A)$.
\end{proof}

The constants in the projection and moment estimates depend on the
base law. The order of choices above allows the base alphabets to grow
without a uniform bound on those constants.

\section{Optimal rates from partial information}\label{sec:partial}

Let $\M$ and $\B$ again denote the minimal authorized and maximal
unauthorized sets. By monotonicity of conditional entropy under further
conditioning, the gap and the maximum cost can be written as
\[
 d(h)=\min_{B\in\B}h(s\mid B)-\max_{A\in\M}h(s\mid A),
 \qquad v(h)=\max_{i\in P}h(i).
\]
In a partial scheme $d(h)>0$ and $h(i)/d(h)$ is participant $i$'s
partial contribution in the terminology of Jafari and Khazaei~\cite{JK}.
Their Theorem~6.1 gives the statistical transfer, also used by
Beimel, Farr\`as and Moya~\cite[Proposition 6.2]{BFM}. The gap can be
arbitrarily small compared with the old secret entropy. To apply
Theorem~\ref{thm:main}, we subtract the largest authorized uncertainty
from every conditional entropy of the secret, stopping at zero. We
then cap the remaining uncertainties at the gap.

\begin{theorem}\label{thm:gap}
If $h\in\cone_{sP}$ and $d(h)>0$, there are perfect schemes with
uniform bit-string secrets and simultaneous asymptotic upper bounds
$h(i)/d(h)$ on the log share sizes per secret bit. More precisely,
for every $\varepsilon>0$ and all sufficiently large $\ell$, the
secret can have length $\ell$ and
$H_0(Z_i)\le \ell(h(i)/d(h)+\varepsilon)$ for all $i$. Moreover,
\begin{equation}\label{eq:gap}
 R(\A)=\max\{d(h):h\in\cone_{sP},\ v(h)\le1,\ h(sP)\le n\}.
\end{equation}
\end{theorem}

We use two operations on almost-entropic vectors. Contraction of $p$
gives $h_{/p}(C)=h(C\mid p)$ on the remaining indices. For a finite
law these coordinates are an average of the entropy vectors conditioned
on each value of $p$, so convexity and limits suffice. A principal
extension on $s$ of weight $a\ge0$ adjoins a coordinate $p$ satisfying
\begin{equation}\label{eq:principal}
       h(p\mid C)=\min\{a,h(s\mid C)\}
       \quad\text{for every set of old indices }C.
\end{equation}
This is a theorem of Mat\'u\v s~\cite[Theorem 2]{MatusConstructions}
in the form given in~\cite[\S2.5]{Csirmaz}. We include the short
argument for this case.

On a quasi-uniform approximation of scale $b$ from
Lemma~\ref{lem:types}, color each old secret value independently
and uniformly in $K=2^{\floor{ba}}$ colors, and let $p$ be its color.
For a fixed $C$, each conditional list has size $L=2^{H(s\mid C)}$,
where we use index names for variables in this approximation.
Given any value of $C$, the expected collision probability of the
color distribution is $1/L+(1-1/L)/K$. Average over values of $C$.
By Markov's inequality and a union bound over the fixed number of sets
$C$, some coloring has each average at most $c(1/L+1/K)$ for a common
constant $c$. Shannon entropy dominates minus the log collision
probability, so Jensen's inequality gives
\[
 \min\{\log K,\log L\}-\log(2c)
 \le H(p\mid C)\le\min\{\log K,\log L\}.
\]
Divide by $b$ and take limits to get~\eqref{eq:principal} simultaneously.

\begin{proof}[Proof of Theorem~\ref{thm:gap}]
Take $a=\max_{A\in\M}h(s\mid A)$. Extend on $s$ with weight $a$ and
contract the new coordinate $p$. Since $h(p\mid s)=0$, the resulting
vector $g$ satisfies
\[
 g(s\mid C)=h(s\mid C)-\min\{a,h(s\mid C)\},\qquad
 g(C)\le h(C)\quad(C\subseteq P).
\]
Thus the first quantity is zero on authorized sets and at least
$d(h)$ on unauthorized sets. Extend $g$ on $s$ with weight $d(h)$,
keep the new coordinate as the secret and delete the old $s$.
The new secret has entropy $d(h)$ since $\varnothing$ is unauthorized.
The two desired conditional entropies are now exactly zero and $d(h)$.
Normalize and apply Theorem~\ref{thm:main}.

In particular, $d(h)\le R(\A)v(h)$ on the entire cone. This is
immediate for $d(h)\le0$, and for a positive gap the construction
also implies $v(h)>0$ by~\eqref{eq:pivot}. Conversely divide a
minimizer for $\bar\sigma$ by $\bar\sigma$. Its maximum share cost
is one, the joint entropy equals that of $P$ and is at most $n$, and
its gap is $1/\bar\sigma=R(\A)$ by Corollary~\ref{cor:rate}.
\end{proof}

\subsection{A single unconditional inequality}

\begin{corollary}\label{cor:certificate}
There exist probability weights $\lambda$ on $\B$, $\mu$ on $\M$,
and $\pi$ on $P$ such that for all jointly distributed finite variables
$S,(Z_i)_{i\in P}$,
\begin{equation}\label{eq:certificate}
 \sum_{B\in\B}\lambda_B H(S\mid Z_B)
   -\sum_{A\in\M}\mu_A H(S\mid Z_A)
       \ \le\ R(\A)\sum_{i\in P}\pi_i H(Z_i).
\end{equation}
The coefficient $R(\A)$ is the smallest possible even when the three
weight vectors may be chosen freely.
\end{corollary}
\begin{proof}
Map the almost-entropic cone linearly to the array
\[
 \big(h(s\mid B)-h(s\mid A)-R(\A)h(i)\big)_{(B,A,i)\in\B\times\M\times P}.
\]
The smallest entry is $d(h)-R(\A)v(h)\le0$. The image is a convex
cone disjoint from the open positive orthant. Separation gives a
nonzero linear functional nonpositive on the image and nonnegative
on the orthant, since both sets are cones. Its coefficients are
nonnegative. Normalize them to sum to one and take the three
marginals to obtain~\eqref{eq:certificate}. In a perfect scheme
the left side equals $H(S)$ and the weighted cost is at most the
maximum share entropy. Taking the supremum of the rates proves
optimality.
\end{proof}

The weights can be real. For any strict complexity bound $t<\sigma(\A)$
one can also use an integer-coefficient information inequality.
Indeed, on the compact set of polymatroids in the normalized access
equations with $h(i)\le t$, the right side minus the left side
of~\eqref{eq:certificate} is at most $R(\A)t-1<0$. Round the
coefficients of this difference in joint entropy coordinates upwards
to a sufficiently fine rational grid. Nonnegativity of entropy
coordinates preserves validity, and the strict margin persists on
the compact set. Clear denominators.

\subsection{The five-participant threshold}

A linear scheme here has secret and shares given by linear images
of a uniform vector over a finite field. Allow arbitrary dimensions and
fields in taking the infimum $\sigma_{\rm lin}$. A contribution vector
is the tuple of share entropies divided by the secret entropy. We take
closures of the sets of contribution vectors. These regions are upward
closed by repetition and independent padding, which can be done within
the same field for linear schemes.

\begin{corollary}\label{cor:five}
Five is the minimum number of participants for which
$\sigma(\A)<\sigma_{\rm lin}(\A)$. In the notation where each word
lists a minimal authorized set, let
\[
 \Gamma_{30}=12+13+23+14+24+15+345 .
\]
Then
\[
  \frac{14}{9}\ \le\ \sigma(\Gamma_{30})\
  <\ 1.6502\ <\ \frac53=\sigma_{\rm lin}(\Gamma_{30}).
\]
Each of the fifteen structures in the separation theorem of
Khazaei~\cite[Theorem 1.2]{Khazaei} has a perfect contribution
region strictly larger than its linear region.
\end{corollary}

\begin{proof}
For at most four participants, the region given by the polymatroid
axioms and the access equations coincides with the closed linear
region, as summarized in~\cite[\S1 and Appendix A.1]{Khazaei}.
The perfect region contains the linear one and satisfies all the
polymatroid constraints, so all three regions agree.

For $\Gamma_{30}$, Farr\`as, Kaced, Mart\'in and
Padr\'o~\cite[\S5.1, Tables 1 and 2]{FKMP} give the linear optimum
$5/3$ and the lower bound $14/9$ for perfect schemes.
The certificate in~\cite[Theorem 6.1]{Khazaei} gives the latter bound
via $2H(Z_1)+3H(Z_2)+3H(Z_3)+H(Z_4)\ge14H(S)$.

For the upper bound we use the partial construction in the proof of
\cite[Theorem 6.2]{Khazaei}. In a weighted sum of components, sum their
entropy vectors normalized to unit secret entropy with the indicated
nonnegative weights. The resulting $h$ is almost entropic. For each
coalition $C$, its weighted access value is $I_h(s;C)$ by linearity.
Thus the difference between the least authorized and greatest
unauthorized access values in that construction is exactly $d(h)$,
and its reported contributions are $h(i)/d(h)$. The ten components
give $d(h)>0$ and $\max_i h(i)/d(h)<1.6502$. Theorem~\ref{thm:gap}
gives the perfect upper bound. The same argument applies to each of
the fifteen partial vectors in~\cite[\S5]{Khazaei}, with numerical
certificates in~\cite{KhazaeiData}. A vector dominated by one of
these witnesses also lies outside the linear region by upward closure.
Taking a convergent subsequence of the bounded perfect contributions
gives the asserted separations.
\end{proof}

All linear images used in a linear scheme are uniform on their
supports. Thus Corollary~\ref{cor:rate} gives the same scalar
threshold for log-alphabet costs.

\section{A duality gap on nine participants}\label{sec:dual}

Corollary~\ref{cor:rate} transfers Csirmaz's 174-participant
separation~\cite[Theorem 21]{Csirmaz} to perfect schemes. To obtain
a smaller pair, we use an algebraic representation on one side and
quantify an obstruction to almost entropicity on the other.

\subsection{The two structures}

For a matroid $M$ on $E$ with rank function $r_M$ and distinguished
element $s$ that is neither a loop nor a coloop, its \emph{port} at $s$
is the access structure
\[
 \Gamma_M=\{A\subseteq E\setminus\{s\}:r_M(As)=r_M(A)\}.
\]
The minimal authorized sets are obtained by removing $s$ from the
circuits containing $s$. The dual rank formula
$r_{M^*}(C)=|C|+r_M(E\setminus C)-r_M(E)$ gives
$\Gamma_{M^*}=\Gamma_M^\perp$.

Let $E=[10]$, $s=6$ and $P=E\setminus\{6\}$. Use the rank-six
matroid $N$ of Larson and Le~\cite[Example 1.3 and equation (1)]{LL}
and put $D=N^*$. To specify both structures explicitly, the bases of
$D$ are all four-subsets of $E$ except the following twenty, where
$\mathtt a$ denotes 10.
\begin{equation}\label{eq:nonbases}
\begin{array}{lllll}
 1234 & 1256 & 1367 & 2357 & 2467\\
 2589 & 258\mathtt a & 259\mathtt a & 289\mathtt a & 3456\\
 3458 & 3468 & 3568 & 4568 & 457\mathtt a\\
 469\mathtt a & 4789 & 5679 & 589\mathtt a & 678\mathtt a .
\end{array}
\end{equation}
The rank of a set is the maximum size of its intersection with a
basis. Testing the port condition and its failure upon deletion of
each member gives $1,4,48$ minimal sets of sizes $4,5,6$ in $\Gamma_N$,
and $10,60$ of sizes $3,4$ in $\Gamma_D$.
In particular $\Gamma_N$ is outside the spanning-set class
of~\cite[Theorem 3]{Kapre}, whose minimal sets are equicardinal bases.

\begin{theorem}\label{thm:nine}
For perfect secret sharing,
\[
      \sigma(\Gamma_N)=1,\qquad
      \sigma(\Gamma_D)\ge\frac{336}{335}.
\]
The infimum on the first side is unattained. More precisely, every
$h\in\cone_E$ satisfying the port equations for $D$ obeys, with
$h_i=h(i)$,
\begin{equation}\label{eq:weighted}
 60h_1+64h_2+27h_3+201h_4+135h_5+
 64h_7+74h_8+41h_9+4h_{10}\ \ge\ 672h_6 .
\end{equation}
\end{theorem}

The positive weights sum to $670$. By Corollary~\ref{cor:rate}
there are finite perfect alphabet schemes for $\Gamma_N$ of rate
strictly greater than $335/336$, whereas every scheme for $\Gamma_D$
has rate at most $335/336$, even with a different secret alphabet.

The underlying asymmetry of rank vectors is due to prior work.
Larson and Le proved that $N$ is algebraic and $D$ is not algebraic.
Boege~\cite{Boege} showed that $D$ is not even almost entropic.
His six intersections and a contraction produce a configuration
violating planar Desargues. We use that configuration to choose
auxiliary variables, retaining linear constraints that apply to
arbitrary share entropies. This gives~\eqref{eq:weighted}, while
perfect realization gives the upper bound on $\sigma(\Gamma_N)$.

\subsection{Approaching rate one}

Larson and Le represent $N$ by the following ten polynomials in
indeterminates $t_1,\ldots,t_6$ over $\mathbb F_2$, in label order.
\begin{align*}
 &t_1,\quad t_2,\quad t_3,\quad t_1t_2t_3(t_4+t_6),\quad
 t_1t_3(t_4+t_5+t_6),\\
 &t_1^2t_2t_3(t_4+t_5),\quad t_1t_2(t_5+t_6),\quad t_4,\quad t_5,\quad t_6 .
\end{align*}
Thus $r_N$ is almost entropic by Mat\'u\v s~\cite[Theorem 1]{MatusAlg}.
Here is the argument for this representation. Evaluate the polynomials
at independent uniform elements of $\mathbb F_q$, $q=2^k$. For any
basis, each input is algebraic over the six basis outputs. For each
input, clear denominators in a polynomial relation over the field of
those outputs. The leading coefficient, after substitution, is a
nonzero polynomial in the inputs by algebraic independence. It
vanishes with probability $O(1/q)$ by the polynomial root bound.
Outside the union of the six exceptional events the outputs restrict
the inputs to a list of bounded size. Even on the exceptional event
the log list size is at most $6\log q$. Hence the entropy of the
basis outputs is $6\log q-O(1)$.

Extending any independent $j$-set to a basis and using subadditivity
bounds its entropy below by $j\log q-O(1)$. Each element in its
closure has conditional entropy $O(1)$ given the set, by the same
polynomial argument. Division by $\log q$ gives $r_N$ in the limit.
Since $r_N$ satisfies the port equations and has all singleton ranks
one, Theorem~\ref{thm:main} and~\eqref{eq:pivot} give
$\sigma(\Gamma_N)=1$. Related statistical constructions from
algebraic matroids appear in~\cite[\S6]{BFM}.

\subsection{Why the infimum is unattained}\label{sec:parity}

Each triple of $D$ is independent, as one sees by completing it to a
basis using~\eqref{eq:nonbases}. Thus the listed sets containing 6 are
circuits, and they cover $E$. In particular $D$ is connected, and so
is its dual $N$. Every point in a connected matroid lies on a circuit
with the dealer, so every participant is pivotal in $\Gamma_N$.
Also $N$ is simple, as is seen by applying the dual rank formula to
pairs.

If a perfect scheme attained complexity one, every participant
would have normalized entropy one by~\eqref{eq:pivot}. The uniqueness
theorem for connected ports~\cite[\S3, Blakley--Kabatianski theorem]{Csirmaz}
states that a polymatroid realizing a connected access structure
with all singleton ranks one, including the dealer, is a matroid
rank function uniquely determined by the structure. Here its
hypotheses hold by pivotality and perfection. Since $r_N$ is one such
function, the unnormalized entropy vector would be $H(S)r_N$.

We explain the obstruction to that entropy vector. It is the Fano
and non-Fano incompatibility of Mat\'u\v s~\cite[proof of Proposition 4.1]{MatusPar},
also used by Beimel and Livne~\cite[Claim 6.3]{BL}. In a realization
of a positive multiple of $r_N$, the variables in any independent set
are mutually independent. On a circuit each variable is determined
by the rest. Fix all but three entries of a circuit at any values of
positive probability. The remaining three variables are pairwise
independent with unchanged individual laws, because every proper
subset of the circuit is independent. Each pair determines the third.
Thus at every possible triple $(x,y,z)$ we have
\[
 p_X(x)p_Y(y)=p_X(x)p_Z(z)=p_Y(y)p_Z(z).
\]
Every pair $(x,y)$ of support values occurs, so these equalities give
uniform laws of the same size. Simplicity and connectedness put each
element on such a circuit. All variables therefore have a common
alphabet size $q_0>1$.

Conditioning on fixed values of an independent set $C$ realizes the
contraction by $C$ at the same scale. Indeed, for any set $A$ of
remaining elements, extend $C$ to a basis of $CA$ using elements
of $A$. Those added variables are still independent uniform after
conditioning, and determine the remaining variables of $A$ together
with the fixed values. By~\cite[Example 1.3]{LL}, contraction of
$123$ in $N$ gives the Fano matroid and contraction of $89\mathtt a$
gives the non-Fano matroid.

For completeness, in both rank-three matroids label a basis $x,y,z$,
the pair points on $xy,xz,yz$ by $u,v,w$, respectively, and the
seventh point on $uz,vy,wx$ by $t$. The three pair points are
collinear in Fano and independent in non-Fano. Each line triple
allows recovery of any entry from the other two. Thus the function
$t(x,y,z)$ is bijective separately in each variable. Choose origins
and identify the three input alphabets with the output by the axis
bijections so that
$t(x,0,0)=x$, $t(0,y,0)=y$, $t(0,0,z)=z$.
Relabel $u,v,w$ by the value of $t$ with the unused argument zero.
Factorization through the three pairs $uz,wx,vy$ gives
\[
 t(x,y,z)=t(t(x,y,0),0,z)=t(x,t(0,y,z),0)=t(t(x,0,z),y,0).
\]
Set $x+y=t(x,y,0)$. The middle identities give $t(x,0,z)=x+z$
and $t(0,y,z)=y+z$. Hence
\[
        t(x,y,z)=(x+y)+z=x+(y+z)=(x+z)+y .
\]
This operation has identity zero, is associative and commutative,
and its translations are bijective, so it is an abelian group law.
Now $u=x+y$, $v=x+z$, $w=y+z$. In Fano, $u=v=0$ fixes $w=-2x$
independently of $x$, forcing $2x=0$ for all $x$. In non-Fano every
$w$ occurs with $u=v=0$, so doubling is surjective. The first group
has even order and the second odd order, contradicting their common
order $q_0$.

\subsection{An integer certificate for the dual bound}\label{sec:integer}

Let $h\in\cone_E$. The only equations specific to the port of $D$
that we impose are
\begin{equation}\label{eq:port}
 h(6\mid A)-\big(r_D(A6)-r_D(A)\big)h_6=0
       \qquad(A\subseteq P).
\end{equation}
In particular the share ranks are free. We describe the auxiliary
variables, then give the exact linear combination yielding
\eqref{eq:weighted}.

\paragraph{An extension for three sets.}
For old index sets $X,Y,Z$ we may adjoin $p$ to an almost-entropic
vector, retaining almost entropicity and imposing
\begin{equation}\label{eq:ak}
 h(p\mid XY)=0,\qquad
 h(U\mid p)-h(U\mid Z)=0\quad(U=X,Y,XY).
\end{equation}
This is the Ahlswede--K\"orner extension used
in~\cite{FKMP,BBFP}. To see it directly, take quasi-uniform
approximations of scale $b$ and use the set names for the corresponding
tuples. A fresh draw from the marginal of $Z$ is compatible with a
fixed possible value of $XY$ with probability $2^{-I(XY;Z)}$, by
Lemma~\ref{lem:types}. Thus a list of
\[
       \left\lceil 2^{I(XY;Z)}
                 (1+\ln|\supp(XY)|)\right\rceil
\]
draws can cover all possible pairs, by the union bound. Fix such a
list and let $p$ be the index of the first compatible entry.
Conditioning on $p$ restricts $U$ to the list given the corresponding
$Z$-value. Hence $H(U\mid p)\le H(U\mid Z)$ for $U=X,Y,XY$.
Similarly $H(Y\mid Xp)\le H(Y\mid XZ)$, and the symmetric bound
holds as well. Since $\log|\supp(XY)|=O(b)$, the log list length
bounds $H(p)$ by $I(XY;Z)+o(b)$. As $p$ is determined by $XY$,
this gives equality up to $o(b)$ for $U=XY$. The chain rule then
gives the two remaining equalities up to $o(b)$. A convergent
subsequence of the bounded scaled extensions proves~\eqref{eq:ak}.

We also use the nonnegative expression
\begin{equation}\label{eq:triple}
 h(p\mid X)+h(p\mid Y)+I_h(X;Y\mid Z)-h(p\mid Z)\ \ge\ 0.
\end{equation}
Conditioning the first two terms further on $Z$ gives the smaller
expression $I_h(X;Y\mid pZ)+h(p\mid XYZ)\ge0$.
The geometric motivation is that if $X,Y,Z$ have ranks two, their
pairwise unions ranks three, and their full union rank four, then
\eqref{eq:ak} gives rank one for $p$ and $h(p\mid X)=h(p\mid Y)=0$.
Equation~\eqref{eq:triple} forces $h(p\mid Z)=0$ as well.
The extension supplies an intersection point of the three lines.
Keeping the equations without substituting the ranks lets us bound
the cost of deviations from this configuration.

\paragraph{Sequence of extensions.}
Use the first six rows of Table~\ref{tab:ak} in order. They use
the triples of lines in Boege's proof~\cite{Boege}, with cyclic
reordering in rows 15 and 16. Contract $13$ and
restrict to
\[
 O=\{1,2,4,5,6,8,12,14,15,16\},\qquad
 g(A)=h(A\cup\{13\})-h(13).
\]
Over $K=\{4,8,12\}$ copy $(15,16,5)$ as $(17,18,19)$, independently
of the old variables given $K$. Thus the marginal on the copied
tuple together with $K$ is unchanged under renaming. This extension
is available for almost-entropic vectors by conditional sampling on
finite approximations and taking a convergent subsequence. The new
singleton entropies are bounded by the corresponding old ones.
Apply the last two rows of Table~\ref{tab:ak} to this extended $g$.
The choice comes from the lift in Yashfe's Desargues argument
\cite[Theorem 18 and Remark 19]{Yashfe}, made explicit for this
minor in~\cite{Boege}. In the rank configuration the triangles
$(2,15,12)$ and $(6,16,8)$ are perspective from $4$, with corresponding
side intersections $5,14,1$. The copy fixes the line through $4,12,8$.
Row 20 joins each of the three copied points to its original, and
row 21 uses two sides through copied vertices and the line through
$14,19$. For the inequality we use only the extension identities.

\begin{table}[!t]
\centering
\caption{Applications of~\eqref{eq:ak}, with contraction and copying at the break.}\label{tab:ak}
\begin{tabular}{cccc}
\toprule
$p$ & $X$ & $Y$ & $Z$\\
\midrule
11 & $\{4,6\}$  & $\{5,8\}$   & $\{9,10\}$\\
12 & $\{4,8\}$  & $\{5,6\}$   & $\{7,9\}$\\
13 & $\{2,11\}$ & $\{4,7\}$   & $\{5,10\}$\\
14 & $\{4,5\}$  & $\{6,8\}$   & $\{7,10\}$\\
15 & $\{3,4\}$  & $\{5,6\}$   & $\{1,2\}$\\
16 & $\{2,5\}$  & $\{3,7\}$   & $\{1,6\}$\\
\midrule
20 & $\{15,17\}$ & $\{16,18\}$ & $\{5,19\}$\\
21 & $\{2,17\}$  & $\{6,18\}$  & $\{14,19\}$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Verification of the linear combination.}
Appendix~\ref{app:coeff} gives the 547 rows. In a set argument the
letters $\mathtt a,\ldots,\mathtt l$ encode $10,\ldots,21$, and a dash
denotes the empty set. The last integer in each row is its multiplier.
In the following list $f$ denotes the vector at the corresponding
stage.
\begin{description}[leftmargin=4.8em,style=nextline,itemsep=1pt,parsep=0pt,font=\normalfont\ttfamily]
 \item[M A B] $f(A)-f(B)$ for $B\subseteq A$.
 \item[S A B] $f(A)+f(B)-f(AB)-f(A\cap B)$.
 \item[P A] The left side of~\eqref{eq:port}.
 \item[A p j] Equation $j$ of~\eqref{eq:ak} in row $p$ of
 Table~\ref{tab:ak}, indexed $0,1,2,3$ in display order.
 \item[T p] The left side of~\eqref{eq:triple} for the same row $p$.
 \item[C A] $g(A)-g(A')$ for $A\subseteq K\cup\{15,16,5\}$,
 with $A'$ obtained by the copy renaming and fixing $K$.
 \item[I A B] $g(A\mid B)-g(A\mid K)$. Here $A$ is on one side of
 the copy and $B$ on the other, allowing base elements. This is
 nonnegative since $g(A\mid B)\ge g(A\mid BK)=g(A\mid K)$ by
 conditional independence.
\end{description}
Encode $g(A)$ by the formal coordinate $h(A\cup\{13\})=g(A)+h(13)$.
The constant cancels in every row on $g$. For \texttt{M} and \texttt{S}
after contraction the label $\mathtt d$ for 13 is already present
in both arguments. For other tags this change is implicit.

For example, \texttt{A 20 1 -4} uses $U=X=\{15,17\}$ and
$Z=\{5,19\}$, contributing
\[
 -4\big(h(\mathtt{dfhk})-h(\mathtt{dk})
        -h(\mathtt{5dfhj})+h(\mathtt{5dj})\big).
\]
Only the equalities \texttt{P}, \texttt{A}, \texttt{C} have signed
multipliers. Expand each row in joint coordinates, multiply and add,
ignoring $h(\varnothing)=0$. The rows involving at least one auxiliary
label, taken alone, cancel all auxiliary coordinates and give an
unconditional inequality $L(h)\ge0$ on $E$. The coefficient vector
has $\ell^1$ norm $2000$ and $L(r_D)=-2$. Thus in particular every
almost-entropic vector is at sup-norm distance at least $1/1000$
from $r_D$. Adding the remaining rows cancels all nonsingleton
coordinates and gives, in order $1,\ldots,10$, the coefficients
\[
               (60,64,27,201,135,-672,64,74,41,4).
\]
Run \texttt{python3 anc/verify\_nine.py} to check these sums from
\texttt{anc/nine.txt}. This proves~\eqref{eq:weighted} and completes
the proof of Theorem~\ref{thm:nine}.

\appendix
\clearpage
\section{Integer multipliers for the dual bound}\label{app:coeff}
Read down each column, from left to right. The row definitions are
in Section~\ref{sec:integer}.
\begingroup
\fontsize{8.2}{8.45}\selectfont
\begin{verbatim}
A 11 0 -143             M 15djkl 15djl 2        M 45cdf 45cd 2          P 258 11
A 11 1 -84              M 23467 3467 2          M 45cdfhj 45cdfj 2      P 2589 2
A 11 2 -118             M 23468 2468 1          M 45dfghij 45dfghj 2    P 258a 59
A 11 3 143              M 2347d 2347 2          M 45dfghij 45dfgij 4    P 3 -27
A 12 0 -59              M 2347dg 2347d 2        M 45dfghj 45dfhj 2      P 34 17
A 12 1 -43              M 234dfg 234dg 2        M 45dfgij 45dgij 4      P 345 -41
A 12 2 -38              M 234f 234 1            M 46789 4678 3          P 34578 1
A 12 3 59               M 235689 25689 2        M 4678d 4678 2          P 3458 2
A 13 0 -73              M 24567a 4567a 30       M 4679a 679a 5          P 347 9
A 13 1 -59              M 24568 2568 3          M 468c 468 2            P 3478 -1
A 13 2 -65              M 24568a 2568a 59       M 468cd 468d 8          P 348 -3
A 13 3 73               M 2456d 2456 5          M 468deij 468dej 7      P 3578 -1
A 14 0 -23              M 24578a 2458a 39       M 468dej 468dj 7        P 3589 -2
A 14 1 -8               M 2457a 2457 4          M 479abc 479ac 5        P 359 2
A 14 2 -14              M 2457ab 2457a 73       M 479ac 479a 5          P 37 11
A 14 3 18               M 24589 2458 3          M 47abce 47abc 5        P 4 -331
A 15 0 -41              M 2467b 247b 73         M 48bce 4bce 5          P 45 193
A 15 1 -28              M 2467bd 2467b 24       M 5679a 679a 1          P 4578 -27
A 15 2 -26              M 2468d 2468 6          M 568b 568 4            P 45789 13
A 15 3 41               M 246bd 246d 5          M 568bce 56bce 1        P 4578a -5
A 16 0 -41              M 246dehij 246deij 7    M 568c 568 1            P 4579 -8
A 16 1 -30              M 246deij 46deij 7      M 56bce 5bce 1          P 457a 79
A 16 2 -22              M 246dfg 24dfg 2        M 56cdg 56dg 1          P 458 -227
A 16 3 41               M 25678 2568 8          M 56cf 5cf 22           P 4589 -3
A 20 0 -6               M 256cd 256d 2          M 579abe 579ae 1        P 4589a 25
A 20 1 -4               M 256dg 256d 1          M 579ae 579a 1          P 458a -51
A 20 2 -4               M 257g 257 8            M 579bce 579be 1        P 459 8
A 20 3 6                M 2589 258 2            M 58cdg 58cd 2          P 459a -8
A 21 0 -7               M 258ab 25ab 59         M 58cdgij 58cdgj 2      P 45a 16
A 21 1 -4               M 258bd 258d 19         M 5cdfg 5cdg 1          P 47 8
A 21 2 -5               M 258dg 58dg 19         M 5cdfghij 5cdghij 2    P 478 13
A 21 3 7                M 26bd 26b 5            M 5cdfhj 5dfhj 2        P 4789 49
C 458 -7                M 26cde 26cd 2          M 5cdghij 5cdgij 2      P 479a -5
C 458c -12              M 26cdehj 26cdej 2      M 6cdhil 6cdhi 1        P 48 68
C 48cf -2               M 26dehij 26dehj 2      M 6dgikl 6dgkl 2        P 489 3
C 4f -2                 M 26dfghk 26dfgh 2      M cdhjl cdhl 1          P 48a 35
C 4fg 13                M 2bcde 2cde 6          P 1 11                  P 49a -90
C 4g -2                 M 2cdehj 2dehj 4        P 1234 30               P 4a 100
C 5 -2                  M 34578 3478 1          P 12345 13              P 5 -199
C 58g 13                M 34589 3589 2          P 1235 -2               P 57 7
C 5c -3                 M 345f 345 3            P 12357 2               P 578 19
C 5cf 13                M 34678 3467 1          P 1245 -11              P 578a -10
C 5f -1                 M 347dg 34dg 17         P 12457 4               P 579 -44
C cfg -1                M 348c 348 3            P 125 -60               P 579a -1
C f -3                  M 34cf 34c 3            P 1347 -6               P 58 -3
C g -4                  M 34dfg 4dfg 17         P 137 -24               P 589a 124
I 6 48j 7               M 357g 357 1            P 145 2                 P 58a 10
I 6 chi 1               M 45678 4678 8          P 1457 -2               P 59 44
I h 26fg 2              M 45678 5678 8          P 145a -2               P 5a -10
I j 15e 2               M 456789 46789 52       P 234 -1                P 7 -28
I j 26ce 2              M 45679a 4567a 8        P 2347 -2               P 78 10
I j 458 4               M 45689a 5689a 124      P 235 2                 P 78a -20
I j 45cf 2              M 4568a 468a 31         P 2357 41               P 79a 6
I j 58cg 2              M 4568e 458e 5          P 2359 -2               P 8 -64
M 12345 1245 7          M 456c 456 3            P 24 27                 P 9 -69
M 123456 12346 30       M 456cd 456d 2          P 245 16                P 9a 25
M 123457 12347 6        M 456f 456 2            P 2457 -4               P a -125
M 12347 1347 6          M 45789 4579 8          P 24578a 39             S 1 3 24
M 12356 2356 2          M 45789a 4578a 5        P 2457a -69             S 1 5 60
M 123567 23567 41       M 4578d 4578 27         P 2458 -3               S 12 15 13
M 12456 2456 7          M 4589a 458a 20         P 24589 3               S 12 2d 1
M 126dfghk 26dfghk 2    M 458b 458 24           P 2458a -39             S 12345 12357 2
M 126dghkl 126dghk 2    M 458bce 48bce 5        P 245a -16              S 12345 12457 4
M 13467 3467 6          M 458c 458 3            P 247 -73               S 12456 24567 4
M 14567a 4567a 2        M 458cd 458d 16         P 248 7                 S 126dfhk 126dghk 2
M 1457d 1457 2          M 458cdf 458cd 2        P 2489 -3               S 126dgkl 126dhkl 2
M 145de 145d 2          M 458dgij 458dij 4      P 248a -4               S 126dhk 12dfhk 2
M 15dejl 15dej 2        M 458dij 458dj 4        P 2578 -8               S 126dkl 12dhkl 2
\end{verbatim}
\endgroup
\clearpage\noindent\textbf{Integer multipliers (continued)}
\begingroup
\fontsize{8.2}{8.45}\selectfont
\begin{verbatim}
S 126dkl 16dgkl 2       S 25g 27g 8             S 46 6a 100             S 5cf cfg 1
S 12d 12f 1             S 25g 56g 1             S 467 46b 31            S 5cfg cdfg 1
S 12df 1dfk 1           S 26b 46b 18            S 468d 478d 2           S 5d df 2
S 12df 2dfk 1           S 26cd 56cd 2           S 46b 4bd 29            S 5de 5dj 1
S 12dfk 2dfhk 2         S 26d 2bd 5             S 46d 47d 8             S 5dej dejl 1
S 12dh 2dhl 1           S 26dehj 2cdehj 2       S 46deij 68deij 7       S 5dj cdj 2
S 12dhk 12dhl 1         S 27 47 30              S 46dh 4dhi 7           S 5djk 5djl 1
S 12dhk 2dhkl 1         S 2b 5b 6               S 478 47d 13            S 5djk 5dkl 1
S 12dkl 16dkl 2         S 2b 6b 13              S 47abc 79abc 5         S 5djl dejl 1
S 12f 2df 1             S 2bd bde 6             S 47d 4dg 8             S 5dk dkl 1
S 13 37 24              S 2bde bcde 6           S 48b 58b 29            S 5e 8e 1
S 145 45a 2             S 2cde cdej 6           S 48c 48d 22            S 5f df 4
S 14567 1456a 2         S 2cdej 2cdhj 3         S 48c 68c 2             S 5g 7g 1
S 145d 147d 2           S 2cdej cdehj 3         S 48cdf 58cdf 2         S 67 68 10
S 14d 47d 2             S 2cdj cdhj 3           S 4a 5a 41              S 68d 68e 4
S 15 25 47              S 2d 4d 29              S 4a 9a 90              S 68de 68dj 4
S 15de 45de 2           S 2d dh 4               S 4abce 7abce 5         S 68de 8dej 3
S 15djl 5dejl 2         S 2dfk dfhk 1           S 4b 8b 29              S 68dej 68dij 4
S 15dkl 5djkl 2         S 2dh 4dh 7             S 4bce abce 5           S 68dej 8deij 3
S 16dg 6dgk 2           S 2dhk dfhk 1           S 4c 5c 13              S 68di 8dij 4
S 16dgk 6dgkl 2         S 2dhl dhkl 1           S 4d 5d 1               S 68e 8de 3
S 16g 1dg 2             S 2f 4f 1               S 4d 8d 9               S 69 6a 25
S 1df dfk 1             S 2g 7g 8               S 4d dg 6               S 6b 8b 5
S 1dkl 5dkl 2           S 34 45 36              S 4df 4di 2             S 6c 8c 2
S 1g dg 2               S 3458 4589 2           S 4dfg 4dfi 2           S 6c cd 3
S 2 4 9                 S 3468 4568 2           S 4dfg dfgh 2           S 6cdil cdhil 1
S 2 5 26                S 347 37g 11            S 4dfg dfgi 2           S 6dg dgk 2
S 2 7 66                S 347 47d 9             S 4dfgh 4dghi 2         S 6dgik 6dikl 2
S 2346 3468 1           S 347d 347g 11          S 4dfghi dfghij 6       S 6dgk dgik 2
S 234dg 347dg 2         S 347g 47dg 8           S 4dfghij 5dfghij 6     S 6di 8di 4
S 235 359 2             S 34c 48c 3             S 4dfgi 4dfhi 4         S 6dik 6dil 2
S 23569 35689 2         S 34d 34f 17            S 4dfi 4dhi 4           S 6dil cdil 1
S 24 27 36              S 34d 47d 2             S 4dgh 4dhi 2           S 78 8a 10
S 245 45a 16            S 34df 34dg 19          S 4f 5f 2               S 79a 7ae 1
S 24567a 45678a 39      S 34f 35f 3             S 4f cf 3               S 79a 9ab 6
S 2456a 4568a 16        S 34f 4cf 3             S 56 67 7               S 79ab 79ae 1
S 2467 246b 18          S 34f 4df 2             S 56 69 44              S 79ab 79bc 5
S 2467 246d 9           S 35 45 2               S 568 56a 10            S 79b 79c 5
S 2467 247d 7           S 35678 45678 1         S 568b 568c 1           S 79be 79ce 1
S 2467 467b 31          S 357 578 1             S 568bc 568ce 1         S 79c 79e 1
S 2467 467d 8           S 36 46 16              S 568c 568e 1           S 7a 8a 10
S 2467d 246bd 24        S 36 67 11              S 56c 56f 22            S 7ab 7ae 5
S 24689 45689 3         S 37g 47g 8             S 56c 58c 2             S 7abc 7abe 5
S 2468a 4568a 4         S 37g 57g 1             S 56c 6cd 5             S 8 a 20
S 246d 24dh 7           S 3f 5f 3               S 56cd 5cdg 1           S 8de 8dj 3
S 246d 256d 3           S 45 48 103             S 57 59 16              S 8dej 8dij 3
S 246d 26df 2           S 45 58 85              S 578 58a 10            S 8dg 8dj 6
S 246d 456d 2           S 45678 5678a 10        S 579be 79abe 1         S 8dgj 8dij 6
S 246d 468d 6           S 45679 4569a 8         S 58b 5bd 6             S 8e de 3
S 246df 26dfg 2         S 45789 4589a 5         S 58b 68b 5             S bc bd 6
S 246dh 46dhi 7         S 457d 458d 16          S 58dg 8dgj 6           S bcd bce 6
S 246dhi 26dhij 7       S 458b 458c 5           S 58dgij 5cdgij 2       S cde cdh 3
S 246dhij 26dehij 7     S 458bc 458ce 5         S 58dgj 8dgij 6         S cde dej 3
S 248 489 3             S 458c 458e 5           S 58e 68e 1             S cdeh cdhj 3
S 248 48a 4             S 458c 58cd 2           S 59 79 28              S cdhj dhjl 1
S 24bd 46bd 29          S 458d 478d 11          S 59bce 79bce 1         S cdhl dhil 1
S 24d 2bd 29            S 459 45a 8             S 5bce 9bce 1           S dfg dfh 2
S 24d 47d 7             S 45a 48a 31            S 5c cd 4               S dfg dgi 2
S 24dfg 34dfg 2         S 45c 48c 10            S 5cd 5cf 12            S dhk dkl 1
S 24f 34f 1             S 45c 56c 3             S 5cd cdh 4             S dhl dil 1
S 256g 56dg 1           S 45cd 56cd 2           S 5cdf 5cdj 6           S dhl djl 1
S 257 578 8             S 45d 45e 1             S 5cdf 8cdf 2           T 11 6
S 258 58b 72            S 45d 47d 16            S 5cdfghj 5dfghij 2     T 12 6
S 258a 258b 59          S 45dfhj 5cdfhj 2       S 5cdfhj 5dfghj 2       T 14 6
S 258b 25bd 13          S 45dgij 58dgij 4       S 5cdfj 5cdhj 6         T 15 2
S 258d 25dg 19          S 45e 5de 1             S 5cdh cdhj 4           T 16 2
S 25b 2bd 19            S 45f 56f 2             S 5cdj cdhj 2           T 20 2
S 25bd 58bd 6           S 46 56 188             S 5cf 5df 7             T 21 2
S 25d 25g 19            S 46 68 64              S 5cf cdf 2
\end{verbatim}
\endgroup

\end{document}